\documentclass[11pt,a4paper]{article}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}

\newcommand{\Op}{\operatorname{Op}^{\mathrm W}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sech}{\operatorname{sech}}
\title{Gaussian calibration of null-cone area loss:\\direct effects versus joint phase-space readout}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the least isotropic Gaussian correction of a nominal classical-center response in an exact finite polarized null-cone model. Direct positive scalar receivers and positive effects have distinct sharp thresholds, the latter involving an amplitude constraint from the retained constant radial momentum. By contrast, an actual covariant phase-space readout with an arbitrary density seed, followed by reporting the unmodified classical scalar loss, requires Gaussian variance at least one per real canonical coordinate. The joint-readout necessity holds for each fixed smooth angular cap: the global response has a full-support Fourier--Stieltjes measure on its observed coordinates, which forces a Gaussian noise marginal and hence the canonical uncertainty bound. The actual positive uncut clock remains finite on the coherent preparations, with uniform bounded-center approximation after finite spectral projection. This is target-only calibration, not randomization of the preparations or a universal gravitational measurement limitation.
\end{abstract}

\section{Observation and calibration contracts}

The capped incoming null-cone canonical chart of Chandrasekaran \cite{Chandra} describes a gravitational focusing scalar $\Xi_y(v)$ by radiative data along each generator. At fixed round corner area density $R^2\epsilon_0$, where $\int_{S^2}\epsilon_0=4\pi$, the normalized uniform-displacement area loss is
\begin{equation}
 f_{\mathrm{glob}}=\frac{1}{4\pi}\int_{S^2}e^{-\Xi_y(1)}\epsilon_0(y).
 \label{eq:glob}
\end{equation}
We use an exact geodesic polarization, a smooth angular section and the entire finite radial cosine menu $0,\ldots,N$, $N\ge1$, quantized after the classical restriction. The full canonical normalization is reconstructed below. In its dimensionless final frame, the actual response has the form
\begin{equation}
 f(z)=\int_{S^2}\exp\!\left[-w(y)\left(
       \eta P_0^2+\sum_{j=1}^N\eta_j(Q_j^2+P_j^2)\right)\right]d\varpi(y),
 \quad d\varpi=\epsilon_0/(4\pi),
 \label{eq:f}
\end{equation}
with $0<\eta_j\le\eta=\max_j\eta_j\in(1/2,1)$, $w=b_t^2\in[0,1]$, $w=1$ on the complement of a finite spherical cap and $w=0$ on a smaller cap. The constant coordinate $Q_0$ does not appear but its conjugate is retained. Write $m=N+1$.

For a full standard coherent state $|c\rangle$ in this fixed frame, with real center $c\in\R^{2m}$ and canonical commutator $i$, let the \emph{nominal target}, not the preparation, be convolved with
\[
 G_\tau(z)=(\pi\tau)^{-m}e^{-|z|^2/\tau},\qquad
 f_\tau=G_\tau*f,\quad \tau>0,\qquad f_0=f .
\]
The real-coordinate variance is $\tau/2$. We impose no renormalization after convolution. We ask when a single positive receiver reproduces $\langle c|E|c\rangle=f_\tau(c)$ for every $c$. A positive \emph{effect} is further required to satisfy $E\le I$. There is a second, more restrictive architecture: a normalized displacement-covariant joint phase-space POVM with any density seed, followed by reporting exactly $f(z)$ of the outcome. These are distinct observation contracts. Joint measurement uncertainty and covariant phase-space noise are classical subjects of quantum measurement theory \cite{Werner,BLW}; the issue here is whether a single specified global scalar report forces that noise, and how the threshold differs from the one for a direct effect.

\begin{theorem}[Sharp blur thresholds]\label{thm:main}
For the actual finite canonical model \eqref{eq:f}, fix $\eta,\eta_j$, allowing the stipulated smooth cap profiles with the same plateau coefficients. The sharp uniform threshold for a bounded positive direct receiver is
\begin{equation}
 \tau_{\rm pos}=2-\eta^{-1}.
\end{equation}
For a direct positive effect it is
\begin{equation}
 \tau_{\rm eff}=\max(\tau_{\rm pos},\tau_{\rm amp}),\qquad
 \prod_{j=1}^N(1+\tau_{\rm amp}\eta_j)
                 \sqrt{1+(\tau_{\rm amp}-1)\eta}=1 ,
 \label{eq:tauamp}
\end{equation}
where the root is unique in $(0,1)$. The lower failures can occur at a finite sufficiently small cap. For a fixed profile when $\tau\ge\tau_{\rm pos}$ the exact effect criterion is
\begin{equation}
 \int_{S^2}\frac{\prod_{j=1}^N(1+\tau\eta_j w(y))^{-1}}
                    {\sqrt{1+(\tau-1)\eta w(y)}}\,d\varpi(y)\le1 .
 \label{eq:fixed}
\end{equation}
In contrast, for each fixed stipulated profile, the set of blur parameters attainable by the normalized displacement-covariant joint readout with arbitrary density seed and report $f$ is exactly $[2,\infty)$.

All original coherent inputs have finite expectation of the actual positive uncut spectral clock in the restricted model. For bounded nominal centers, each constructed effect admits calibration with vanishing uniform error after a sufficiently large finite clock spectral projection.
\end{theorem}

The cut and physical frame are fixed within each model and for every choice of $\tau$. In the uniform direct theorem the profile may be changed with the plateau coefficient held fixed by the physical radius choice. We do not assert the sharp direct threshold for each individual cap below the positive-factor regime, nor a universal measurement blur. In particular the joint threshold is conditional on covariance and the specified scalar report; direct effects are not required to estimate phase-space coordinates first. No full outgoing spacetime, fluctuating corner, other polarization, or physical preparation-channel theorem is claimed.
The companion paper \cite{CompanionClock} uses the same restricted finite polarized null-cone setup to demonstrate an obstruction to bare-center calibration of a positive receiver, including a finite-clock variant. The present paper retains that setup and instead determines the Gaussian target-blur thresholds for direct positive receivers, effects, and covariant joint readout with a fixed scalar report. The common canonical construction is reproduced here for self-containedness; the distinct threshold statements are the subject of this paper.

\section{Characteristic data and the global shape}

Fix corner density $R^2\epsilon_0$, with total area $4\pi R^2$, and fix the angular identification and the other corner data of the incoming chart. The conformal shape itself may fluctuate. The two shape coordinates of \cite[Eq.~(4.17)]{Chandra} have target metric $d(z^1)^2+e^{2z^1}d(z^2)^2$. The line $z^2=0$ is totally geodesic, with unit tangent metric, so its scalar characteristic transfer is exact.

To obtain a globally smooth angular section on the sphere, choose a point $o$ and a smooth orthonormal frame of the reference round metric $g_0$ on $S^2\setminus\{o\}$, for example its stereographic frame. Let $A$ be the symmetric trace-free endomorphism with eigenvalues $1,-1$ in this frame. For small $t>0$, choose $b_t$ smooth, between zero and one, zero on the radius-$t$ cap and one outside the radius-$2t$ cap. Set
\[
 I_t=\int_{S^2}b_t^2\epsilon_0,\qquad
 \chi_t=b_t/\sqrt{I_t},\qquad \chi_*=\frac1{\sqrt{I_t}}.
\]
The endomorphism $\chi_t A$, extended by zero, is smooth on the sphere. Prescribe the shape metric as
\begin{equation}
 \overline q(v,y)(X,Y)
 =g_0\bigl(X,\exp[\chi_t(y) z(v)A(y)]Y\bigr).
 \label{eq:shape}
\end{equation}
It is positive definite and has determinant one relative to $g_0$. This construction makes no assumption of a globally nonvanishing polarization frame, and requires no angular discontinuity. Each chosen finite cap gives smooth data.

For the actual symmetric characteristic triangle of \cite[Appendix A.4]{Chandra}, put $d=1-\epsilon$, $D=d/2$, $w=1-r-l$, $s=r-l$, with $r,l\geq0$, $r+l\leq d$. In the geodesic polarization, its scalar field satisfies
\begin{equation}
 Z_{rl}=\frac{Z_r+Z_l}{w},\qquad W=wZ,\qquad W_{ww}-W_{ss}=0.
 \label{eq:wave}
\end{equation}
The second relation follows directly by rewriting the first in $(w,s)$. Along the side $r+l=d$, the canonical value and momentum are
\begin{equation}
 Q=Z,\qquad P=-\frac{\epsilon^2 R^2}{8\pi G_N}Z_w,
 \qquad W|_{w=\epsilon}=\epsilon Q,\quad W_w|_{w=\epsilon}=Q-bP,
 \quad b=\frac{8\pi G_N}{\epsilon R^2}.
 \label{eq:canonical}
\end{equation}
The symmetric chart for one cone uses only the half-side $r\in[0,D]$ in the symplectic pairing. Let
\begin{equation}
 f_0(r)=\sqrt{2/d},\qquad
 f_n(r)=\frac{2}{\sqrt d}\cos(k_n(2r-d)),\quad k_n=\frac{n\pi}{d},
 \qquad 1\le n\le N.
 \label{eq:cos}
\end{equation}
These are orthonormal on the half-side and extend by reflection to the other half. The nonconstant derivatives are mutually orthogonal with squared norms $4k_n^2$. The actual separable data are
\begin{equation}
 Q(r,y)=\chi_t(y)\sum_{n=0}^N q_n f_n(r),\qquad
 P(r,y)=\chi_t(y)\sum_{n=0}^N p_n f_n(r).
 \label{eq:initial}
\end{equation}
Because $\int\chi_t^2\epsilon_0=1$, the one-form $\int\epsilon_0\int_0^D P\,\delta Q\,dr$ is exactly $\sum p_n\delta q_n$. This fixes $[\widehat q_n,\widehat p_m]=i\hbar\delta_{nm}$ without an additional scale. Reflection symmetry gives identical axis profiles. On either axis $w=v$, $s=\pm(1-v)$, solution of \eqref{eq:wave} using \eqref{eq:canonical} yields the common scalar profile, with $\chi_t$ omitted,
\begin{align}
 z(v)&= f_0(q_0-bp_0+b\epsilon p_0/v)
        +\sum_{n=1}^N\big(F_n(v)q_n+bH_n(v)p_n\big),\label{eq:z}\\
 F_n(v)&=\frac{2(-1)^n}{\sqrt d\,v}
       \left(\epsilon\cos^2\theta_n+k_n^{-1}\sin\theta_n\cos\theta_n\right),
 \qquad \theta_n=k_n(v-\epsilon), \notag\\
 H_n(v)&=-\frac{2(-1)^n}{\sqrt d\,k_n v}\sin\theta_n\cos\theta_n .
 \notag
\end{align}
In fact $W_w=Q-bP$ is the derivative initial datum for each wave oscillator, and its spatial cosine on either axis is $(-1)^n\cos\theta_n$. The constant mode is the actual zero-frequency solution, not an incorrectly normalized limit of $f_n$.

The focusing in \cite[Eqs.~(3.26), (C.22)]{Chandra} is exactly
\begin{equation}
 \Xi_y(v)=\frac{\chi_t(y)^2}{4}\int_\epsilon^v s\,z'(s)^2\,ds.
 \label{eq:Xi}
\end{equation}
For \eqref{eq:shape}, the squared trace contraction of the logarithmic radial derivative is $2\chi_t^2 z'^2$, giving the factor $1/4$ in \eqref{eq:Xi}. Angular derivatives of the fixed frame do not enter this generator-wise focusing expression. All profiles are smooth at fixed $\epsilon>0$ and finite phase vectors give finite focusing. The incoming expansion remains positive by the exponential slope relation in \cite[Eq.~(3.26b)]{Chandra}. This is a capped incoming chart, not a claim about smooth vertices or a bounded full spacetime. The actual uniform-displacement loss of \cite[Eq.~(4.37)]{Chandra} is $2R\int e^{-\Xi_y(1)}\epsilon_0$, thus \eqref{eq:glob}.

\section{Full radial canonical normal form}

The flux identity of \cite[Eq.~(C.34)]{Chandra} follows in the polarized scalar equation by differentiation:
\[
 \partial_l(w^4 Z_r^2)+\partial_r(w^4 Z_l^2)
       =-2w^3(Z_r-Z_l)^2.
\]
Integration over the triangle yields
\[
 \epsilon^4\int_0^d(Z_r^2+Z_l^2)dr\le
 2\int_\epsilon^1 v^4 z'(v)^2dv
 \le2\int_\epsilon^1 v z'(v)^2dv,
\]
where the scalar angular factor has been omitted. On the outer side $Q_r=Z_r-Z_l$ and $(2b/\epsilon)P=Z_r+Z_l$. The sum of squares is half the sum of these squared combinations, and symmetry doubles the half-side integral. Thus with the angular factor omitted the scalar integral in \eqref{eq:Xi} is at least
\[
 \frac{\epsilon^4}{2}\sum_{n=1}^N k_n^2 q_n^2
   +\frac{\epsilon^4}{8}\Big(\frac{2b}{\epsilon}\Big)^2
                            \sum_{n=0}^N p_n^2 .
\]
This controls the whole form, irrespective of mixed radial terms.

Squeeze and nondimensionalize every pair by $q_n=\sqrt{b\hbar}\,x_n$,
$p_n=\sqrt{\hbar/b}\,\kappa_n$, so $[x_n,\kappa_m]=i\delta_{nm}$. Put
$\lambda=b\hbar$, $\xi=(x_1,\ldots,x_N,\kappa_1,\ldots,\kappa_N)^T$,
$r_0=\kappa_0$. The actual partial quadratic is
\begin{align}
 \Xi_y(v)&=\lambda\chi_t(y)^2 X(v;\xi,r_0),\label{eq:X}\\
 X(v;\xi,r_0)&=\frac14\int_\epsilon^v s
             \big(l(s)^T\xi+h_0(s)r_0\big)^2 ds,\notag\\
 l&=(F_1',\ldots,F_N',H_1',\ldots,H_N')^T,\qquad
 h_0(s)=-f_0\epsilon/s^2 .\notag
\end{align}
The matrices of $X$ are independent of physical $\lambda$ and angular cutoff. The preceding flux computation implies
\begin{equation}
 X(1)\ge\frac{\epsilon^4}{2}\sum_{n=1}^N k_n^2 x_n^2
             +\frac{\epsilon^2}{2}\sum_{n=0}^N\kappa_n^2.
 \label{eq:lower}
\end{equation}
The coordinate $x_0$ drops out of the derivative in \eqref{eq:z}, but its conjugate momentum does not. On $(\xi,r_0)$ the full form is positive definite. Write
\[
 X(1)=\xi^TB\xi+2r_0h^T\xi+er_0^2,\quad
 v_0=B^{-1}h,\quad \zeta=e-h^TB^{-1}h>0 .
\]
A square completion must be a canonical change on \emph{all} pairs, not a conditional freezing of $r_0$. If $J$ denotes the standard symplectic matrix on the nonconstant pairs, the map
\begin{equation}
 \xi'=\xi+v_0r_0,\qquad r_0'=r_0,\qquad
 x_0'=x_0+v_0^TJ\xi
 \label{eq:shear}
\end{equation}
is symplectic: $\{\xi',x_0'\}=J(-Jv_0)-v_0=0$,
$\{\xi',\xi'^T\}=J$, $\{x_0',r_0'\}=1$, with the remaining cross brackets zero. It transforms $X(1)$ to $\xi'^TB\xi'+\zeta (r_0')^2$.

Apply Williamson's symplectic normal form \cite{Williamson} to the entire matrix $B>0$, giving coefficients $\nu_j>0$ on each paired coordinate, $j=1,\ldots,N$. This follows by orthogonal skew-block reduction of $B^{1/2}JB^{1/2}$ and congruence back to canonical variables. Put $\nu_{\max}=\max_j\nu_j$. Scale the remaining canonical pair as
$r_0'=\sqrt{\nu_{\max}/\zeta}\,P_0$, $x_0'=\sqrt{\zeta/\nu_{\max}}\,Q_0$.
In the resulting dimensionless frame $z=(Q_0,\ldots,Q_N,P_0,\ldots,P_N)$ the final form is exactly
\begin{equation}
 \Xi_y(1)=\lambda\chi_t(y)^2
          \left[\nu_{\max}P_0^2+
                 \sum_{j=1}^N\nu_j(Q_j^2+P_j^2)\right].
 \label{eq:normal}
\end{equation}
Every linear canonical change is implemented by a metaplectic unitary in this finite system, as in the standard Weyl calculus \cite{Folland}. All pairs remain quantum, including a normalizable vacuum of the transformed constant pair when we choose the preparations below.

For each cap, fix the physical radius $R$ so that
\begin{equation}
 \lambda\chi_*^2\nu_{\max}=\eta,\qquad
 R^2=\frac{8\pi G_N\hbar\,\chi_*^2\nu_{\max}}{\epsilon\eta}.
 \label{eq:tune}
\end{equation}
For each finite $N$ this is a genuine positive radius. When comparing different admissible cap profiles we hold the plateau coefficient $\eta$ fixed by this choice; for any one profile the physical radius is fixed for all calibration parameters. In particular $1/2<\eta<1$ is attainable, not an arbitrarily assumed oscillator coefficient. In the final frame let $B_y(v)$ denote the real matrix of $\Xi_y(v)$. Equations \eqref{eq:X} and \eqref{eq:normal} imply
\begin{equation}
 0\le B_y(v)\le B_y(1)\le\eta I .
 \label{eq:matrix}
\end{equation}
These are classical matrix inequalities preserved by the full linear congruence. They do \emph{not} imply exponential inequalities of noncommuting quantum operators. We will use this bound only through the spectral estimate in Section~\ref{sec:clock}.

\section{Direct scalar calibration}\label{sec:direct}

\subsection{Construction and the positivity threshold}

At fixed angular value $w\in[0,1]$ put
\[
 \gamma_0=\eta w,\qquad\gamma_j=\eta_jw,\qquad
 \beta_i=\frac{\gamma_i}{1+\tau\gamma_i},\qquad
 C_\tau(w)=(1+\tau\gamma_0)^{-1/2}
                      \prod_{j=1}^N(1+\tau\gamma_j)^{-1}.
\]
Completing the square in each real coordinate gives the exact smoothed local target
\begin{equation}
 f_{\tau,w}(c)=C_\tau(w)
     \exp\!\left[-\beta_0p_{0,c}^2-
                 \sum_{j=1}^N\beta_j(q_{j,c}^2+p_{j,c}^2)\right],
 \qquad f_\tau=\int f_{\tau,w(y)}\,d\varpi(y).
 \label{eq:smoothed}
\end{equation}
The absent $Q_0$ coordinate contributes factor one in this convolution. In a paired oscillator, complex coherent coordinate
$\alpha=(q_c+ip_c)/\sqrt2$ has Poisson number distribution of mean $|\alpha|^2$. With $\widehat n_j$ the number operator, the bounded number multiplier
$(1-2\beta_j)^{\widehat n_j}$ has coherent expectation
$\exp[-\beta_j(q_c^2+p_c^2)]$. The multiplier is well defined even for negative base, since $\beta_j\le\eta<1$, and is positive when $\beta_j\le1/2$; base zero means the vacuum projection.

In the constant pair the momentum distribution of a coherent state is $\pi^{-1/2}e^{-(p-p_c)^2}$. Therefore
\[
 \langle c_0|e^{-d_w\widehat P_0^2}|c_0\rangle
 =(1+d_w)^{-1/2}e^{-d_wp_c^2/(1+d_w)},\qquad
 d_w=\frac{\gamma_0}{1+(\tau-1)\gamma_0}.
\]
The full exact angular receiver which reproduces \eqref{eq:smoothed} is thus
\begin{align}
 E_{\tau,w}
   &=A_\tau(w)e^{-d_w\widehat P_0^2}
         \mathbin{\otimes}\prod_{j=1}^N(1-2\beta_j)^{\widehat n_j},
 \label{eq:angularE}\\
 A_\tau(w)&=[1+(\tau-1)\eta w]^{-1/2}
            \prod_{j=1}^N(1+\tau\eta_jw)^{-1},\notag\\
 E_\tau&=\int_{S^2}E_{\tau,w(y)}\,d\varpi(y).\notag
\end{align}
The product denotes independent tensor factors on the nonconstant pairs. This is a strongly measurable, uniformly bounded, self-adjoint operator family (use the common momentum and number representation). All denominators are strictly positive for $\tau\ge0$ since $\eta<1$. Coherent expectation commutes with its weak angular integral. There is no freezing of the constant pair.

If $\tau\ge2-1/\eta$, each $\beta_j\le1/2$, so all factors and $E_\tau$ are positive. For the uniform necessity take $\tau<2-1/\eta$ and a maximal paired index $j_*$ with $\eta_{j_*}=\eta$. The full vacuum density $\rho_0$ and uniform phase mixture $\rho_u$ of a coherent ring of complex radius $\sqrt u$ in that pair (others in their frame vacua) satisfy
\begin{equation}
 \rho_u=e^{-u}\sum_{n\ge0}\frac{u^n}{n!}
      |n_{j_*},0_{\rm others}\rangle\langle n_{j_*},0_{\rm others}|
       \ \ge e^{-u}\rho_0,\quad u>0 .
 \label{eq:ring}
\end{equation}
Their blurred targets are $V_t=\int C_\tau(w)d\varpi$ and
$U_t=\int C_\tau(w)e^{-2\beta_{j_*}(w)u}d\varpi$. On the plateau
$\beta_{j_*}(1)>1/2$, so
\[
 e^{-u} C_\tau(1)-C_\tau(1)e^{-2\beta_{j_*}(1)u}>0 .
\]
The full difference $e^{-u}V_t-U_t$ is positive for a sufficiently small finite cap: its plateau value occupies all but cap area fraction $a_t/(4\pi)$, with $a_t=2\pi(1-\cos 2t)$, and the absolute adverse contribution is at most that fraction since the targets lie in $[0,1]$. Inequality \eqref{eq:ring} forces $U_t\ge e^{-u}V_t$ for any positive receiver with these exact expectations. Its violation proves the uniform necessity, including unbounded positive receivers with finite expectations by spectral truncation. In fact approximate calibration of these two means requires error at least $(e^{-u}V_t-U_t)/(1+e^{-u})$. Both preparations are ordinary normalized full-frame states. There is no angular postselection or incoherent replacement of the physical scalar function.

\subsection{Exactly when the positive receiver is an effect}

Suppose $\tau\ge\tau_{\rm pos}$. The exact norm of the positive bounded receiver \eqref{eq:angularE} is
\begin{equation}
 \|E_\tau\|=\int_{S^2}A_\tau(w(y))\,d\varpi(y).
 \label{eq:norm}
\end{equation}
Indeed the upper bound is the angular integral of the factor norms. For the lower take the joint nonconstant vacuum and normalized constant-pair momentum packets concentrating near $p_0=0$. The same sequence attains the joint supremum of the factors in the limit for every angle. Bounded convergence gives \eqref{eq:norm}, with no ideal momentum eigenstate. The constant-pair amplitude in $A_\tau$ can exceed one for $\tau<1$; positivity alone thus does not address effect normalization.

A bounded operator is uniquely determined by its coherent expectation at all centers. In the joint Hermite basis, the coherent diagonal times $e^{|\alpha|^2}$ is
\[
 \sum_{\mu,\nu}\frac{B_{\mu\nu}}{\sqrt{\mu!\nu!}}
                \overline{\alpha}^{\,\mu}\alpha^\nu.
\]
Its power series and derivatives converge absolutely on compact sets, by boundedness and factorial denominators. If the diagonal vanishes, independent Wirtinger derivatives at zero recover zero for every $B_{\mu\nu}$. Hence $\|E_\tau\|\le1$ is necessary as well as sufficient in the positive-factor regime. This proves the fixed-profile criterion \eqref{eq:fixed}.

For the uniform criterion, $\log A_\tau(w)$ is convex on $[0,1]$: explicitly its second derivative is
\[
 \frac{(\tau-1)^2\eta^2}{2[1+(\tau-1)\eta w]^2}
 +\sum_j\frac{\tau^2\eta_j^2}{(1+\tau\eta_j w)^2}\ge0.
\]
Since $A_\tau(0)=1$, $A_\tau(1)\le1$ suffices pointwise on the whole angular profile. Its reciprocal
\[
 H(\tau)=\prod_j(1+\tau\eta_j)\sqrt{1+(\tau-1)\eta}
\]
is strictly increasing on $\tau\ge0$, from $\sqrt{1-\eta}<1$ at zero to $\prod_j(1+\eta_j)>1$ at one. This gives the unique root in \eqref{eq:tauamp}. If $\tau_{\rm pos}\le\tau<\tau_{\rm amp}$, then $A_\tau(1)>1$, and for a sufficiently small finite cap \eqref{eq:norm} exceeds one since it contains $(1-a_t/(4\pi))A_\tau(1)$. Coherent-diagonal uniqueness rules out any alternative bounded effect. Below $\tau_{\rm pos}$ the two-state positivity obstruction already applies for some admissible cap. This proves the sharp uniform direct-effect threshold, including equality. It does not classify cancellations that might restore positivity for a particular profile below $\tau_{\rm pos}$.

An actual counterexample to using $\tau_{\rm pos}$ alone for effects is the full $N=1$ menu, with $\eta_1=\eta=3/5$. Tune the radius as in \eqref{eq:tune}. At $\tau_{\rm pos}=1/3$, the plateau reciprocal norm satisfies
\[
 H(1/3)^2=(6/5)^2(3/5)=108/125<1 .
\]
A sufficiently small finite cap then yields $\|E_{1/3}\|>1$, even though the smoothed targets are all between zero and one and the constructed receiver is positive. This amplitude obstruction is from the retained constant-pair factor, not a limitation of the single nonconstant oscillator calculation. The sharp direct thresholds are now proved.

\section{Joint covariant readout}\label{sec:joint}

Specify the multidimensional Weyl displacement $D(q,p)=\exp[i(p\cdot\widehat Q-q\cdot\widehat P)]$. The covariant phase-space family of interest (cf.~\cite{Werner,BLW}) is
\[
 M_\sigma(dz)=(2\pi)^{-m}D(z)\sigma D(z)^*\,dz ,
\]
where $\sigma$ is any positive trace-one density, with no Gaussian or moment assumption. After this readout the reported scalar is exactly the original $f(z)$ of \eqref{eq:f}. Normalization is genuine: for two square-integrable vectors the integral of the squared overlap $|\langle\psi,D(q,p)\phi\rangle|^2$ against $(2\pi)^{-m}dq\,dp$ equals $\|\psi\|^2\|\phi\|^2$, by Parseval in $p$ and integration in $q$ using the displacement action $e^{ip\cdot(x-q/2)}\phi(x-q)$. The spectral decomposition of $\sigma$ gives normalization by Tonelli. The induced effect $E_\sigma=\int f(z)M_\sigma(dz)$ then satisfies $0\le E_\sigma\le I$.

For the actual coherent input $|c\rangle=D(c)|0\rangle$, phases cancel in the POVM law, which is $(2\pi)^{-m}\langle c-z|\sigma|c-z\rangle dz$. The outcome is $c+U$ with probability
\[
 d\mu_\sigma(u)=(2\pi)^{-m}\langle-u|\sigma|-u\rangle\,du .
\]
This reflected Husimi law is independent of the input center. Its characteristic function is
\begin{equation}
 \Phi_\sigma(k)=e^{-|k|^2/4}\tr[\sigma e^{-ik\cdot\widehat z}].
 \label{eq:Husimi}
\end{equation}
One direct proof, avoiding any seed moment assumption, uses the position marginal. For a pure seed $\phi$, the coherent-state Gaussian wave function and Parseval in momentum give the unreflected marginal
\[
 \int(2\pi)^{-m}|\langle q,p|\phi\rangle|^2dp
   =\int \pi^{-m/2}e^{-|x-q|^2}|\phi(x)|^2dx.
\]
The same holds for a mixed seed by its positive spectral resolution. Its position characteristic is thus the seed position characteristic multiplied by $e^{-|k_Q|^2/4}$. A real orthogonal symplectic rotation (a passive unitary transformation of the oscillators) maps any direction $k$ to a pure position direction and preserves the vacuum and coherent family. This establishes the full characteristic formula; reflection supplies its minus sign. In particular a vacuum seed has covariance one per real readout coordinate, not $1/2$, because both the input and measurement contribute vacuum fluctuations.

\subsection{The true scalar report fixes the observed noise}

The fact that the scalar report is not the whole measured point makes the converse nontrivial. Denote by $\pi_{\rm obs}$ the orthogonal coordinate projection deleting only $Q_0$. On its $d_{\rm obs}=2N+1$ coordinates $x$ the actual response is
\[
 g(x)=f(z)=\int_{S^2} e^{-w(y)x^TAx}\,d\varpi(y),
 \qquad A>0\ \text{diagonal},
\]
where $A$ contains the $\eta_j$ paired coefficients and the retained $\eta$ momentum coefficient. In particular $f$ need not be integrable, due to its cyclic direction and shear-free angular cap. For each $w>0$, let $\mu_w$ be the centered dual Gaussian probability of covariance $2wA$, and set $\mu_0=\delta_0$. Its characteristic is exactly $e^{-w x^TAx}$. Consequently
\begin{equation}
 g(x)=\int e^{ik\cdot x}\,\mu_f(dk),\qquad
 \mu_f=\int_{S^2}\mu_{w(y)}\,d\varpi(y).
 \label{eq:Fourier}
\end{equation}
This finite positive measure includes the atom from the zero cap. It has full support since the true plateau has positive angular mass and contributes a strictly positive-density Gaussian of covariance $2A$. There is no assumption of an integrable or uniformly bounded mixed Fourier density near zero, nor a small-cap limit.

Let $\Phi_{\rm obs}(k)=\Phi_\sigma(\pi_{\rm obs}^Tk)$ be the observed-noise characteristic. The actual mean of the report and its target have respective Fourier--Stieltjes measures, by Fubini in \eqref{eq:Fourier},
\[
 \Phi_{\rm obs}(k)\mu_f(dk),\qquad e^{-\tau|k|^2/4}\mu_f(dk).
\]
Equality for all coherent centers is equality of their Fourier transforms for every observed real $x$. Uniqueness of Fourier transforms of finite complex measures follows by testing against Schwartz functions, using Fourier inversion and Fubini. Thus the multipliers agree $\mu_f$-almost everywhere. Their continuity and the full support of $\mu_f$ imply agreement at every $k$. This handles the actual atom, any singularity of the mixed density, and the omitted $Q_0$ exactly, without dividing by a distribution. Therefore the complete necessary and sufficient condition on the seed is
\begin{equation}
 \tr[\sigma e^{-i(\pi_{\rm obs}^T k)\cdot\widehat z}]
       =e^{-(\tau-1)|k|^2/4},\qquad k\in\R^{d_{\rm obs}}.
 \label{eq:seed}
\end{equation}
It determines the observed Weyl-characteristic restriction, not necessarily the entire seed.

\subsection{Sharp threshold for arbitrary seeds}

Because $N\ge1$, choose one fully observed pair. Restriction of \eqref{eq:seed} to its coordinate and momentum axes gives individual seed spectral characteristic functions $e^{-(\tau-1)s^2/4}$. For $\tau<1$ this violates the modulus bound for a probability characteristic function. For $\tau\ge1$ the position and momentum spectral laws are centered Gaussians of variance $(\tau-1)/2$, including the degenerate zero-variance case. Their second moments have thus been \emph{inferred}, not assumed.

The CCR uncertainty inequality then requires this common variance to be at least $1/2$. In domain-safe form, decompose $\sigma$ into normalized pure vectors with positive weights. Finite weighted quadrature second moments give finite position and weak-derivative norms of all positive-weight vectors in this pair. For each such vector the imaginary part of $\langle Q\psi,P\psi\rangle$ has absolute value $1/2$ by integration by parts with position cutoffs (the $L^2$ norms of $Q\psi$ and $\partial_Q\psi$ justify the limit). The weighted Cauchy--Schwarz inequality thus gives $\sqrt{\operatorname{Var}_\sigma Q\,\operatorname{Var}_\sigma P}\ge 1/2$, without requiring the simultaneous unbounded product domain. As both variances equal $(\tau-1)/2$, this is $\tau\ge2$.

Conversely at $\tau=2$ use the product vacuum seed. For $\tau>2$, displace that vacuum with independent Gaussian center density $G_{\tau-2}$ and mix the resulting seed vectors. This defines a density operator (a product thermal seed) of characteristic $e^{-(\tau-1)|k|^2/4}$, by multiplying the vacuum characteristic $e^{-|k|^2/4}$ by the center Gaussian characteristic. Its full readout noise in \eqref{eq:Husimi} is exactly $G_\tau$. It therefore realizes the true scalar target for the fixed $f$, with all input preparations unmodified. The seed mixture here is part of the stipulated measurement, not displacement of incoming states.

This proves the remaining sharp threshold in Theorem~\ref{thm:main} for every fixed cap, of whatever stipulated finite size, and arbitrary density seeds. The additional requirement of a joint readout explains why this threshold is higher than the direct effect threshold. No conclusion is asserted for arbitrary noncovariant readouts or a different postprocessing function.

\section{The positive uncut clock}\label{sec:clock}

\begin{lemma}[Coherent vectors in positive exponential domains]\label{lem:exp}
Let $C$ be any real symmetric $2m$-dimensional matrix with
$0\le C\le\eta I$, $0<\eta<1$. Use dimensionless canonical commutators $[Q_j,P_k]=i\delta_{jk}$ and the positive self-adjoint quadratic
$H_C=\Op(z^TCz)$. For every standard multimode coherent vector $|c\rangle$ of real phase-space center $c$,
\begin{equation}
 \|e^{H_C/2}|c\rangle\|^2
 \le (1-\eta)^{-m}
        \exp\!\left(\frac{\eta|c|^2}{1-\eta}\right).
 \label{eq:lemma}
\end{equation}
This is the actual positive spectral form, also when $C$ is singular.
\end{lemma}

\begin{proof}
First let $C>0$ and write $S^TCS=\diag(\nu_1,\ldots,\nu_m,\nu_1,\ldots,\nu_m)$ in a Williamson frame. The Weyl symbol of the bounded heat operator $e^{-sH_C}$, for $s\ge0$, is
\begin{align}
 A(s)e^{-z^TT(s)z},\quad
 A(s)&=\prod_i\sech(s\nu_i),\notag\\
 T(s)&=S^{-T}\diag(\tanh(s\nu_i),\tanh(s\nu_i))S^{-1}.
 \label{eq:heat}
\end{align}
Here and below paired diagonal entries are in canonical block order. Indeed, in one pair the scalar quadratic heat symbol for $\nu(Q^2+P^2)$ has prefactor $\sech(s\nu)$ and exponent $-\tanh(s\nu)(Q^2+P^2)$, by the Mehler kernel. It also follows by solving the quadratic Weyl heat equation with initial symbol 1: for ansatz $A e^{-\beta(Q^2+P^2)}$ the coefficients satisfy $\beta'=\nu(1-\beta^2)$ and $A'/A=-\nu\beta$. The product heat kernel and metaplectic covariance give \eqref{eq:heat}.

In the original coordinates the standard coherent Wigner density is precisely $\pi^{-m}e^{-|z-c|^2}$. Gaussian integration, for $s\ge0$, yields the actual heat expectation
\begin{equation}
 L_c(s)= A(s)\det(I+T(s))^{-1/2}
           \exp[-c^TT(s)(I+T(s))^{-1}c].
 \label{eq:Laplace}
\end{equation}
There is no covariance assumption about the coherent state expressed in the Williamson coordinates.

For real $s\in(-1/\eta,0]$ one has $0\le -T(s)\le |s|C\le |s|\eta I$, by the scalar inequality $\tanh(|s|\nu_i)\le |s|\nu_i$ followed by congruence. Thus all real denominators of \eqref{eq:Laplace} remain nonzero there and the positive square-root branch is real analytic throughout $(-1/\eta,\infty)$, with a local holomorphic continuation near each point of this real interval. We must still justify that evaluating this formula at negative $s$ gives a finite \emph{spectral} exponential expectation.

Let $\mu_c$ be the positive spectral probability measure of $H_C$ in $|c\rangle$. At $s>0$, the $j$th derivative of the heat expectation is $(-1)^j\int E^j e^{-sE}\,d\mu_c(E)$. Monotone convergence as $s\downarrow0$, with analyticity of \eqref{eq:Laplace}, gives the finite moments $\int E^j\,d\mu_c(E)=(-1)^j L_c^{(j)}(0)$ for every $j$. The Taylor series near zero and monotone summation of the positive exponential series now give $\int e^{rE}d\mu_c(E)=L_c(-r)$ for small $r>0$.

For clarity, let $r_*=\sup\{r\ge0:\int e^{rE}d\mu_c<\infty\}$. It is positive. On $0<r<r_*$ the moment generating function is analytic locally by domination by a larger finite exponential, and agrees with $L_c(-r)$ on the common real interval by analytic uniqueness. If $r_*<1/\eta$, monotone limits of its derivatives as $r\uparrow r_*$ would yield every finite tilted moment $\int E^j e^{r_*E}d\mu_c$ equal to the corresponding derivatives of the real-analytic expression at $r_*$. This expression has a Taylor expansion of positive radius there. Summing its positive monomial moments under the tilted measure by monotone convergence therefore gives $\int e^{(r_*+h)E}d\mu_c<\infty$ for small $h>0$, a contradiction. Hence $r_*\ge1/\eta$, and evaluation at $r=1$ is justified. This argument requires only real-axis analytic continuation and positivity, not a claimed complex disk free of all possible denominator zeros.

At $s=-1$, put $U=-T(-1)$. The form is $0\le U\le C\le\eta I$ and $A(-1)\le1$. Consequently
\[
 \int e^E\,d\mu_c
 =A(-1)\det(I-U)^{-1/2}\exp[c^TU(I-U)^{-1}c]
 \le (1-\eta)^{-m}e^{\eta|c|^2/(1-\eta)} .
\]
The determinant bound uses $2m$ real coordinates. The last exponent uses scalar calculus of $U$ itself. At no step have we exponentiated an operator comparison of unrelated quadratics.

For $C\ge0$ possibly singular, take $C_h=C+hI$ with $h>0$ and $\eta+h<1$. On the finite Hermite span every real symmetric quadratic changes total excitation by at most two and has norm at most $K(M+2)$ on levels at most $M$, by the usual creation and annihilation formulas. Iteration bounds the norm of its $j$th power there by $K^j\prod_{i=0}^{j-1}(M+2i+2)$ times the original norm. Each finite Hermite vector is thus analytic for the symmetric quadratic, and Nelson's analytic vector theorem \cite{Nelson} gives essential self-adjointness on this common span. Since $C$ factors as a sum of real linear squares, its closure is nonnegative. This holds also for $C_h$.

On the common core $H_{C_h}f=H_C f+hH_I f\to H_C f$. The resolvent identity on the dense range of $(H_C+i)$ applied to core vectors, with the resolvents uniformly bounded by one, gives strong resolvent convergence. Bounded continuous spectral tests in a fixed vector consequently converge. Apply this to $\min(e^E,A)$ on $E\ge0$, first let $h\downarrow0$ in the bound just proved with $\eta+h$, and then $A\uparrow\infty$ by monotone convergence. This proves \eqref{eq:lemma} for the actual singular quadratic, without a fictitious invertible symplectic squeeze in a degenerate direction.
\end{proof}

This estimate is uniform in all orientations and ranks of the partial matrices, even if they fail to commute. In particular it covers the cyclic coordinate of the final form, the zero angular cap, and the initial radial cut.

\subsection{Application to the actual clock}

In the scalar polarization, \cite[Eq.~(4.18)]{Chandra} is the integral of squares of the Hermitian linear derivative of the profile. A real linear square equals its Weyl quadratic exactly. Thus the actual partial focusing operator is $H_{B_y(v)}$ in the notation of Lemma~\ref{lem:exp}, not the Weyl exponential of its classical quadratic. At fixed round density the ordering of the source's positive clock \cite[Eqs.~(5.4)--(5.5)]{Chandra} reduces to the quadratic form
\begin{equation}
 {\mathfrak C}[\psi]=\frac{R}{4\pi}\int_{S^2}\epsilon_0(y)
                  \int_\epsilon^1\|e^{H_{B_y(v)}/2}\psi\|^2\,dv .
 \label{eq:clock}
\end{equation}
This uses the full sphere and the uncut positive spectral exponential. The matrix dependence is measurable by the same common-core strong-resolvent argument as in the lemma. By \eqref{eq:matrix} and \eqref{eq:lemma},
\begin{equation}
 {\mathfrak C}[|c\rangle]\le
 R(1-\epsilon)(1-\eta)^{-(N+1)}
          \exp\!\left(\frac{\eta|c|^2}{1-\eta}\right).
 \label{eq:clockbound}
\end{equation}
The estimate includes every angle and every partial cut, including singular matrices. The finite coherent span is dense (orthogonality to the coherent family makes every coefficient of the entire Bargmann series vanish). It lies in the form domain by the integrated graph norm. The positive form is closed as the increasing limit of bounded forms with the spectral focusing exponential cut at a finite maximum. Explicitly a Cauchy sequence in the limiting form norm plus Hilbert norm converges in each bounded cutoff form norm, and taking a supremum preserves the uniform Cauchy bound. Monotone convergence gives \eqref{eq:clock}. Therefore it defines a densely defined positive self-adjoint operator $\widehat{\mathfrak C}$ by the closed form representation theorem. No density result for the unprojected full nonlinear gravitational clock is inferred.

For $|c|\le C_0$ put $M_{C_0}=R(1-\epsilon)(1-\eta)^{-m}
\exp[\eta C_0^2/(1-\eta)]$. The normalized spectral cap on the actual clock is $P_L=\mathbf1_{[0,L]}(\widehat{\mathfrak C})$. For $L>M_{C_0}$ the normalized vector $|c;L\rangle=P_L|c\rangle/\|P_L|c\rangle\|$ exists, with squared overlap $a_L(c)=\langle c|P_L|c\rangle\ge1-M_{C_0}/L$. The pure-state trace distance (half the trace norm) between this vector and the original is $\sqrt{1-a_L(c)}\le\sqrt{M_{C_0}/L}$. Thus for every constructed effect realizing $f_\tau$ exactly on coherents, its expectation on the normalized projected state differs from the same nominal target by at most $\sqrt{M_{C_0}/L}$, uniformly on the bounded center set. A direct bounded positive receiver that is not a contraction has the analogous bound multiplied by its norm. Compression of the POVM to the projected range is normalized there, but need not remain displacement-covariant, and we assert neither exact projected calibration nor a sharp necessity for arbitrary compressed readout. The clock is the clock of the incoming preparations, not an assumption about realization of a measuring device or its abstract seed. This finishes the finite-clock assertion of Theorem~\ref{thm:main}.

\section{Target smoothing is not preparation smoothing}

If instead one actually randomizes the input displacement by $G_\tau$ and asks the receiver to match the mean of the corresponding original labels, the required equation for a bounded receiver $E$ is $G_\tau*Q_E=G_\tau*f$ with $Q_E(c)=\langle c|E|c\rangle$. This cannot cure an unblurred exact calibration obstruction. Gaussian convolution is injective on bounded continuous functions, considered as tempered distributions: its Fourier multiplier $e^{-\tau|k|^2/4}$ is smooth and nowhere zero, hence the product of a distribution with it can vanish only if the distribution itself vanishes (test locally against compactly supported smooth functions, dividing by the multiplier there). Thus $Q_E=f$. The solution constructed above changes the nominal mathematical target alone, not both sides of the actual preparation-response equation. We do not assert that every Gaussian-randomized input with unbounded centers has finite clock expectation.

The two readout thresholds in this paper compare precisely specified architectures on the same finite canonical shape model. They are not a universal prescription for a minimum gravitational resolution. The actual Fourier--Stieltjes structure of the unweighted global sphere report and the full canonical constant-pair normalization are essential in identifying respectively the joint threshold and the direct amplitude constraint. The source's Weyl prescription is a different observation contract and need not impose bare-center calibration. The full two-polarization theory, fluctuating corner, prescribed smooth vertex, physical preparation or detector implementation, arbitrary angular harmonic subspaces, and infinite radial limit remain outside this result.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation. Human checking and understanding cover some, but not all, parts of the work; comprehensive human verification is not claimed.

\end{document}